\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Zeros of Schubert matroid Z-polynomials for arbitrary Ferrers shapes},pdfauthor={Chengyi Fang}}
\newtheorem{theorem}{Theorem}
\newcommand{\E}{\mathbb E}
\newcommand{\Cat}{\mathrm{Cat}}
\DeclareMathOperator{\arctanh}{arctanh}
\title{Zeros of Schubert matroid \(Z\)-polynomials\\ for arbitrary Ferrers shapes}
\author{\href{https://orcid.org/0009-0006-1237-7763}{Chengyi Fang}}
\date{9 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Uniformly over positive rank-\(n\) Schubert shapes, the \(Z\)-polynomial
has \(n-O(n/\log n)\) simple negative zeros. Their angles
\(2\arctan\sqrt{-t}\) are uniformly distributed on \((0,\pi)\) with the
same counting error. An absolute annulus about the unit circle contains
only simple negative zeros at every rank, with asymptotic angular spacing
\(\pi/n\) near \(-1\). The total conformal distance of all zeros from the
negative axis is bounded uniformly. For all sufficiently large ranks the
zeros of least and greatest modulus are unique, simple and negative.
First returns of restricted Motzkin paths give the bulk and annulus
results. Noncrossing matching counts give the extremes and a Bessel limit
for boards with \(o(n)\) nonempty rows.
\end{abstract}

\section{The path model and results}

Proudfoot, Xu and Young introduced the matroid \(Z\)-polynomial in
\cite{pxy}. The extended binary Golay matroid gives a counterexample
to real-rootedness in general \cite{eb}. The nested matroid
conjecture is open \cite{problems}. Alexandersson's Motzkin--rook
formula \cite{ale} describes the Schubert matroid of a partition
\(\lambda_1\ge\cdots\ge\lambda_n\ge1\) using the Ferrers board of row
lengths \(\lambda_{i+1}-1\), \(1\le i<n\). Alexandersson also
reports strict log-concavity of the \(Z\) and \(\Gamma\) coefficients
and real-rootedness through rank 27 \cite{ale}. All-zero results for
uniform matroids are due to Xie and Zhang \cite{xz}. Mogensen's
contemporaneous notes cover one-column boards, boards with at most
14 nonempty rows, and certain two-block cases \cite{mogensen}.
Our earlier all-zero results concern specified long-column families
\cite{longcolumns}. The present results allow arbitrary Ferrers shapes.

For \(J\subseteq[n-1]\), let \(m_k(J)\) count the length-\(n\) Motzkin
excursions with \(k\) up-steps that have positive height at every time
in \(J\). Such a path starts and ends at zero, stays nonnegative, and
takes steps \(0,\pm1\). For a probability distribution \(\mu\) on
these required-time sets put
\[
 Z_\mu(t)=\E_\mu\sum_k m_k(J)t^k(1+t)^{n-2k},\qquad
 F_n(x)=\E_\mu\sum_k m_k(J)x^{n-2k}\bigl((x^2-1)/4\bigr)^k.
\]
Then \(Z_\mu(t)=(1-t)^nF_n((1+t)/(1-t))\).
For an ordinary Schubert matroid, choose a non-nesting rook placement uniformly,
and use its occupied row times as \(J\). This gives its \(Z\)-polynomial
up to a positive scalar. Nonnegative placement weights with positive
total weight also induce such a distribution. The polynomial \(F_n\)
has degree and parity \(n\). If \(\mu(\varnothing)>0\), \(Z_\mu\) is
reciprocal of degree \(n\) and positive for \(t\ge0\).

\begin{theorem}[Bulk]\label{th:bulk}
Uniformly in \(n\ge2,\mu\) and \(0\le a<b\le\pi\), the number of
simple negative roots of \(Z_\mu\) with
\(a<2\arctan\sqrt{-t}<b\) is \(n(b-a)/\pi+O(n/\log n)\).
\end{theorem}

\begin{theorem}[Annulus]\label{th:annulus}
There is an absolute \(a_0>1\) such that, for all \(n\ge1\) and all
\(\mu\), every root with \(a_0^{-1}\le |t|\le a_0\) is simple and
negative. In a fixed angular interval about \(\pi/2\), consecutive
roots have gaps \((\pi+o(1))/n\). In a smaller fixed interval every
point is within \((\pi/2+o(1))/n\) of a root. Both errors are uniform.
For each fixed integer \(\ell\), a zero satisfies
\[
 t=-1-\frac{(2\ell+\mathbf{1}_{\{n\ \mathrm{even}\}})\pi+o(1)}{n}.
\]
These are all limit positions in the coordinate \(n(t+1)\) on bounded
sets along each parity. For odd \(n\), the central zero equals \(-1\).
\end{theorem}

\begin{theorem}[Conformal concentration]\label{th:concentration}
For \(n\ge2\) suppose \(\mu(\varnothing)>0\).
Given a zero \(t_j\), set \(x_j=(1+t_j)/(1-t_j)\) and take the
upper half-plane solution \(z_j\) of \(x_j=(z_j+z_j^{-1})/2\).
Put \(g_j=|\log|z_j||\) and \(\phi_j=\arg z_j\). For an absolute \(H\)
and every interval \(I\subseteq[0,\pi]\),
\[
 \sum_j g_j\le H,\qquad
 \left|\#\{j:\phi_j\in I\}-n|I|/\pi\right|\le (8/\pi)\sqrt{2Hn}.
\]
Both bounds also hold with
\(L_n=\log(4n\,4^{n-1}/\binom{2n-2}{n-1})<\log(8n^{3/2})\)
in place of \(H\). Every compact positive real interval and every
closed unit-circle arc avoiding \(-1\) has a uniform zero-free
neighborhood.
\end{theorem}

For \(L\ge0\) and \(0<d<\pi\), the number of roots with
\(e^{-L}\le |t|\le e^L\) at angular distance at least \(d\) from
the negative axis is at most
\(\min(H,L_n)/\arctanh(\sin(d/2)/\cosh(L/2))\).
The empirical measures of all complex \(x_j\) converge to the
arcsine law on \([-1,1]\). Indeed at most \(H/\epsilon\) values
have \(g_j>\epsilon\), and the others differ from \(\cos\phi_j\)
by at most \(e^\epsilon-1\).

\begin{theorem}[Extremes]\label{th:extremes}
For some absolute \(N\), in every ordinary Schubert board of rank
\(n\ge N\) the roots of least and greatest modulus are unique,
simple, negative and reciprocal. With arbitrary nonnegative placement
weights and empty weight one, if \(h=o(n)\) rows are nonempty,
the same simplicity, signs and strict modulus ordering hold for any
fixed number of roots at both extremes. Their scaled locations
obey the Bessel law \eqref{eq:bessel}. If \(\gamma_1/n^2\to\infty\),
the least-modulus root is \(-(1+o(1))/\gamma_1\), and all other
roots lie outside \(|t|\le c/n^2\) for an absolute \(c>0\).
Here \(\gamma_1\) is the coefficient of \(u\) in the unnormalized
\(\Gamma(u)\) defined by \(Z(t)=(1+t)^n\Gamma(t/(1+t)^2)\).
\end{theorem}

\section{Uniform estimates for first returns}

Write \(x=(z+z^{-1})/2\), \(s=z^2\), and \(p_n(s)=z^nF_n(x)\).
The same transform applies to the unaveraged polynomials \(p_{n,J}\).
They are real with reversal degree \(n\). In the \(s\)-coordinate,
a horizontal step has weight \(d=(1+s)/2\) and an up/down pair
has weight \(e^2=(s-1)^2/16\). For the weight \(a_b(s)\) of a first
return of length \(b\), the unrestricted excursion recurrence
\(A=1+dvA+e^2v^2A^2\) gives
\begin{equation}
 f_s(v)=\sum_{b\ge1}a_b(s)v^b
       =\frac{1+dv-\sqrt{(1-v)(1-sv)}}{2}.
 \label{eq:symbol}
\end{equation}
The root is one at zero. The unrestricted length-\(m\) polynomial
equals the \(m\)th moment of \(d+eY\), where \(Y\) has semicircle
law on \([-2,2]\) of variance one. Its even moments \(\Cat_k\)
count the noncrossing pairings of the \(2k\) nonhorizontal steps.
Thus \(a_1=d\) and \(a_b=e^2\E(1-U+Us)^{b-2}\) for \(b\ge2\),
with \(U=(Y+2)/4\) of beta law \((3/2,3/2)\).
For \(|s|\le1\) and \(\delta=|1-s|>0\), the bound
\(|1-U+Us|^2\le1-U(1-U)\delta^2\) gives
\begin{equation}
 |a_b(s)|\ll (1+\delta^{-1})(1+b)^{-3/2}.
 \label{eq:first}
\end{equation}
On each half of the beta interval, the integral is bounded
by \(C(1+(b-2)\delta^2)^{-3/2}\) using the density at its nearer
endpoint. The factor \(e^2\) has modulus \(\delta^2/16\).

Let \(S\) be the unilateral shift, \(X=(2I+S+S^*)/4\), and
\(T_s=I-(1-s)X\) on \(\ell^2(\mathbb N_0)\). This step operator
satisfies \(I-T_s^*T_s\ge\delta^2 X(1-X)\).
The spectral measure of \(X\) at \(e_0\) is beta \((3/2,3/2)\),
by the Catalan moments or the sine transform. Since
\(\E[1/(U(1-U))]=8\), spectral Cauchy--Schwarz gives
\(\langle X(1-X)h,h\rangle\ge1/8\) when \(h_0=1\).
For the projection \(P\) off \(e_0\), solve
\(b=PT_s(e_0+vb)\) with \(|v|<1\) and \(Pb=b\), using a
Neumann series. Its first-return interpretation gives
\(T_s(e_0+vb)=(f_s(v)/v)e_0+b\). Comparing squared norms yields
\[
 1-|f_s(v)/v|^2\ge \|e_0+vb\|^2-\|T_s(e_0+vb)\|^2\ge\delta^2/8 .
\]
Continuity extends the bound to \(|v|=1\).

On \(\ell^2(\mathbb Z)\) define \(K_s(i,j)=a_{j-i}(s)\) for \(i<j\)
and zero otherwise. Its norm equals \(\sup_{|v|=1}|f_s(v)|\).
Write \(Q=\operatorname{diag}(q_i)\), with \(q_i=0\) at required
positive times and \(1\) at allowed return times, extended outside
the range arbitrarily with \(0\le q_i\le1\).
The inverse of \(I-K_sQ\) has norm \(O(1+\delta^{-2})\).
The quantitative Jaffard theorem \cite[Theorem 1.2]{gk} with
decay exponent \(3/2\) gives
\begin{equation}
 |(I-K_sQ)^{-1}(i,j)|\le C(1+\delta^{-1})^B(1+|j-i|)^{-3/2}
 \label{eq:inverse}
\end{equation}
for absolute \(C,B\), because the input decay constant in
\eqref{eq:first} and the inverse norm have polynomial control.
The \((i,j)\) entry sums the first-return sequences from \(i\) to
\(j\), with the factor \(q\) at every arrival. This follows
from the Neumann series, which is finite at any fixed entry by
triangularity.

\section{The angular count}

Put \(m=\lfloor n/2\rfloor\). The first-return segment crossing
\(m\) has endpoints \(i\le m<n-j\). Write \(G_i,H_j\) for the
return entries from \(0\) to \(i\) and from \(0\) to \(j\) in
the reversed mask, respectively. The mask checks the arrivals
at the ends of the crossing segment through \(G_i,H_j\).
Thus
\begin{equation}
 p_n(s)=\E_\mu\sum_{i=0}^m\sum_{j=0}^{n-m-1}G_i(s)H_j(s)a_{n-i-j}(s).
 \label{eq:middle}
\end{equation}
Let \(\Phi_{n,R}=\E_\mu[(\sum_{i\le R}G_i)(\sum_{j\le R}H_j)]\),
truncating within the ranges of \eqref{eq:middle}, and let \(\Phi_n\)
be the untruncated amplitude. In \(n^{3/2}p_n\), the truncation
error is \(O((1+\delta^{-1})^{O(1)}(R^{-1/2}+n^{-1}))\).
Indeed for \(l=n-i-j\ge n/4\), sum the endpoint tails against
\(a_l=O((1+\delta^{-1})n^{-3/2})\). For \(l<n/4\), both endpoints
have index at least \(n/4-O(1)\), and at most \(l+1\) pairs cross
the midpoint for each \(l\). Their sum costs
\(O((1+\delta^{-1})^{O(1)}n^{-3}\sum_{l\le n/4}(1+l)^{-1/2})\)
before normalization. Also \(\Phi_{n,R}\) approximates \(\Phi_n\)
with error \(O((1+\delta^{-1})^{O(1)}R^{-1/2})\).

Let \(c_j=[v^j](1-v)^{1/2}\) and \(c(s)=\sqrt{1-s}/(4\sqrt\pi)\).
For \(l\ge2\), \eqref{eq:symbol} gives
\(a_l(s)=-\frac12\sum_{j=0}^l c_jc_{l-j}s^j\). Splitting at \(l/2\)
and using the binomial coefficient asymptotic gives, uniformly
on \(|s|=1\),
\begin{equation}
 l^{3/2}a_l(s)=c(s)+s^l\overline{c(s)}+O(l^{-1/2}).
 \label{eq:twoterm}
\end{equation}
In the first half \(l^{3/2}c_{l-j}=-1/(2\sqrt\pi)+O((j+1)/l)\).
Summation against \(|c_j|\ll(1+j)^{-3/2}\) and extension of the
truncated series each cost \(O(l^{-1/2})\). The reversed half
gives the conjugate term. Applying \eqref{eq:twoterm} to the
truncated \eqref{eq:middle}, with \(R=\lfloor n^{1/3}\rfloor\)
and \(B_n=c\Phi_{n,R}\), yields
\begin{equation}
 n^{3/2}p_n(s)=B_n(s)+s^n\overline{B_n(s)}
    +O((1+\delta^{-1})^{O(1)}(R^{-1/2}+n^{-1/2}+R/n)).
 \label{eq:bulk}
\end{equation}
Here the reversed term uses the identity
\(s^{-i-j}G_iH_j=\overline{G_iH_j}\) on the circle.

The polynomial \(\Phi_{n,R}\) has degree \(\le2R\) and its value
at zero is at least one, since \(a_b(0)\ge0\) and both sums start
with one. Equation \eqref{eq:inverse} bounds \(\log^+|\Phi_{n,R}|\)
by an integrable function independent of \(n,R,\mu\), of the form
\(C+C'\log(1+\delta^{-1})\). Jensen's formula also bounds the
circle mean of \(\log^-|\Phi_{n,R}|\). For \(s=e^{2i\phi}\), discard
\(\delta<1/\log n\) and \(|\Phi_{n,R}(s)|\le n^{-1/16}\), whose
combined angular measure is \(O(1/\log n)\). In the retained
set the error in \eqref{eq:bulk} is \(o(|B_n|)\).
There are \(O(R+1)\) retained components in any interval, by the
degree of the trigonometric equation for \(|\Phi_{n,R}|^2=n^{-1/8}\).
That equation cannot be identically satisfied by the value at zero
and the maximum principle. Across the retained components the
variation of \(\arg B_n\) sums to \(O(R+1)\). Each linear factor
of \(\Phi_{n,R}\) traces a translated circle of argument variation
at most \(2\pi\) away from zeros, and \(c\) has bounded variation
of argument on the open arc.

Multiply \eqref{eq:bulk} by \(e^{-in\phi}\). The resulting
leading term \(2|B_n|\cos(n\phi-\arg B_n)\) gives alternating
strict signs of \(F_n(\cos\phi)\) at successive phase levels in
\(\pi\mathbb Z\). On each component, the net phase increase is at
least \(n\) times its length minus the argument variation. The
number of distinct sign changes in \((a,b)\) is therefore at
least \(n(b-a)/\pi-O(n/\log n)\). Over the whole interval at most
\(O(n/\log n)\) degrees remain after these odd-multiplicity roots
are counted once each. This bounds the number of nonsimple roots.
The lower counts in the complementary intervals give the upper
bound, proving Theorem~\ref{th:bulk}.

\section{A common annulus}

For \(-1\le s\le0\), the variable \(1-U+Us\) is symmetric about
the nonnegative center \((1+s)/2\). Its integer moments are
nonnegative by expansion at that center. All \(a_b(s)\) are
nonnegative, hence \(\Phi_n(s)\ge1\).
On each compact part of the closed disk away from \(1\), the
truncation estimate makes \(\Phi_n\) uniformly equicontinuous.
For fixed \(R\) its approximants are convex combinations of
finitely many polynomials given by the endpoint masks.
There is thus a closed relative neighborhood \(U_1\) of \([-1,0]\),
inside a larger compact neighborhood away from \(1\), on which
every \(\Phi_n\) has real part at least \(1/2\). Every sequence
has a subsequence with a uniform limit \(\Phi\) there and with
convergent finite joint endpoint mask distributions.

For \(l=n-L\), with \(L\) fixed, use the splitting of the
coefficient convolution from \eqref{eq:twoterm}. If \(s_n\to s_0\)
in \(U_1\), \(|s_n|\le1\), \(|s_n|^n\to0\), then
\(n^{3/2}a_{n-L}(s_n)\to c(s_0)\).
If \(\sigma_n\to s_0\) on the circle and \(\sigma_n^n\to\eta\), then
\[
 n^{3/2}a_{n-L}(\sigma_ne^{v/n})\longrightarrow
          c(s_0)+\eta e^v s_0^{-L}\overline{c(s_0)}
\]
locally uniformly in \(v\in\mathbb C\).
The bounded-index terms tend to \(c(s_0)\); the terms at bounded
distance from the far endpoint vanish in the first case and
give the second term in the second case. After normalization
the tail with both indices greater than \(R\) costs \(O(R^{-1/2})\),
uniform on compacts of \(v\) since \(|\sigma_ne^{v/n}|^j\le e^{|v|}\).

The return estimate and midpoint truncation on these neighborhoods
then give the corresponding limits for \(n^{3/2}p_n\):
\begin{equation}
                  B,\qquad B+\eta e^v\overline B,\qquad
                  B=c(s_0)\Phi(s_0)\ne0 .
 \label{eq:limit}
\end{equation}
For the second limit at modulus \(>1\), reverse all polynomials
in each product of \eqref{eq:middle}. This brings the argument
inside the closed disk and multiplies the tail bound by at most
\(e^{|v|}\). The factor \(s_0^{-i-j}\) gives the conjugation of
the endpoint product in the limiting term.

Suppose there are roots \(s_n\in U_1\) that are nonunit or
nonsimple at arbitrarily large ranks. The first limit excludes
a subsequence with \(|s_n|^n\to0\). On a remaining subsequence
write \(s_n=\sigma_n e^{v_n/n}\), \(v_n=n\log|s_n|\) bounded and
real. The second limit gives \(v_n\to0\) after extraction and
\(\eta=-B/\overline B\). The limiting function \(B(1-e^v)\)
has a unique simple root in \(|v|<1\). Rouché gives one root
there counting multiplicity. Since \(p_n\) is real and
reciprocal the local roots are invariant under \(v\mapsto-\bar v\).
The unique root \(v_n\) is therefore purely imaginary, and as it
is real it equals zero. This proves the uniform large-rank claim.

Take \(z=(1-\sqrt t)/(1+\sqrt t)\) with \(\Re\sqrt t\ge0\).
On the unit circle \(s=z^2\in[-1,0]\), and a fixed closed annulus
maps into \(U_1\) by compactness, allowing either branch at
negative \(t\). A root of unit \(s\)-modulus in this set has
negative \(t\), with multiplicity preserved by the local map.
The point \(t=1\) has positive path sum. At every fixed rank
\(p_n>0\) for \(-1<s\le0\) because the single first-return
piece contributes \(a_n(s)>0\) and all other terms are
nonnegative. At \(s=-1\), paths contributing the constant term in
\(x\) at even rank or the linear term at odd rank have the
same sign, and include a wholly positive excursion. At rank
one use \(F_1=x\). Thus the unit circle at each rank has at
most the simple zero at \(t=-1\). Compactness of the fixed-rank
probability simplex and Rouché around this simple zero exclude
bad roots arbitrarily close to the unit circle. Shrink the
annulus once for the finitely many remaining ranks.

For the local statements, take centers
\(\sigma_n=e^{2i\phi_n}\) in a fixed smaller arc about \(-1\).
On the extracted subsequence \eqref{eq:limit} has simple
imaginary zeros spaced by \(2\pi i\), one within \(\pi\) of zero.
Rouché gives one finite root near each, and symmetry makes it
purely imaginary in \(v\). If the center is already a root, the
limit is \(B(1-e^v)\); the disks at \(0,2\pi i\) and uniform
convergence on the intervening segment exclude additional
roots between them. Dividing these imaginary distances by \(2n\)
gives the angle gaps and covering distances. A subsequence of
any proposed failures would have these limits, so the errors
are uniform. At the central point \(\sigma_n=-1\), \(B>0\) and
\(\eta=(-1)^n\). Its limit lattice in \(v\), with
\(d(-\tan^2(\phi/2))/d\phi=-2\) at \(\phi=\pi/2\), proves
the final claim of Theorem~\ref{th:annulus}.

\section{Conformal concentration}

On \(x=\cos\phi\), \(F_n\) is a matrix element of products of
the contraction \(xI+i\sin\phi(S+S^*)/2\) and projections off
zero height. In particular \(|F_n|\le1\) on \([-1,1]\).
The paths strictly positive at all interior times contribute
\((x^2-1)P_{n-2}^{(1,1)}(x)/(4(n-1))\), where \(P_j^{(1,1)}\)
is the Jacobi polynomial. The unrestricted length-\(j\) path
weight is \(P_j^{(1,1)}(x)/(j+1)\), by the excursion recurrence
and the Gegenbauer generating function. All path leading
coefficients are positive. Taking the leading coefficient
of \(F_n\) and dividing by \(2^n\) gives
\[
 p_n(0)\ge \frac{\binom{2n-2}{n-1}}{4n\,4^{n-1}}.
\]
Thus \(p_n(z^2)/p_n(0)\) is monic with constant one and its unit
circle modulus is at most \(e^{L_n}\). The central binomial
bound \(\binom{2m}{m}\ge4^m/(2\sqrt m)\) gives the simpler estimate
on \(L_n\). Also \(p_{n,J}\) is the \((0,n)\) entry in
\eqref{eq:inverse}. Dividing that estimate by \(p_n(0)\) bounds
the positive log by an integrable function of \(z\) on the unit
circle, with absolute integral bound \(H\).

The two solutions over each \(x_j\) are reciprocal. Since
\(t_j\ne0\) and \(t_j\notin\mathbb R_{>0}\), exactly one is in
the upper half-plane. Jensen's formula bounds \(\sum_j g_j\)
by the circle mean of the positive log modulus.
Soundararajan's discrepancy inequality \cite[Theorem 2]{sound}
applied to the upper arc gives the angular bound.
The number estimate follows from
\(g_j=\arctanh(2\Re\sqrt{t_j}/(1+|t_j|))\).

For the zero-free neighborhoods, on any compact \(K\subset(-1,1)\)
in the real \(s\)-coordinate all return factors are positive and
\(p_n(s)\ge a_n(s)\). For \(m=n-2\) the unrestricted polynomial
in this coordinate is
\[
 \binom{m+2}{2}^{-1}\sum_{j=0}^m b_jb_{m-j}s^j,\qquad
 b_j=(3/2)_j/j! .
\]
This follows from the Gegenbauer generating function. The numerator
divided by \(b_m\) tends to \((1-s)^{-3/2}\) uniformly on smaller
disks, since \(b_{m-j}/b_m\le1\) and tends to one for fixed \(j\).
As \(b_m\asymp\sqrt{1+m}\), this bounds \(n^{3/2}p_n(s)\)
below by a positive constant on \(K\), including the finitely
many first ranks by positivity. Equation \eqref{eq:inverse}
bounds its modulus uniformly in a complex neighborhood of \(K\).
A smaller neighborhood is zero-free by Cauchy's derivative estimate.
The sets asserted in the theorem map into such real compact
intervals under \(s=((1-\sqrt t)/(1+\sqrt t))^2\).
The map is locally continuous on each set, choosing the square
root of positive real part.

\section{The extreme roots}

In the unnormalized \(\Gamma\), match each up-step with its
down-step. The coefficient \(\gamma_k\) now counts noncrossing
matchings of \(k\) arcs on \([n]\), weighted by the placements
whose occupied rows they cover. An arc \((a,b)\) covers
\(a\le i<b\). Write \(w_J\) for the weight of placements with
row set \(J\), with \(w_\varnothing=1\).
Replacing any nonempty matching by the arc between its extreme
endpoints covers all its previously covered rows. Therefore
\[
 \gamma_1=\binom n2+\sum_{J\ne\varnothing}w_J(\min J)(n-\max J),
 \qquad \gamma_k\le\gamma_1\Cat_k\binom{n-2}{2k-2}.
\]
The bound gives \(\Gamma(v/\gamma_1)\to1+v\) locally uniformly
if \(\gamma_1/n^2\to\infty\). On \(|u|=1/(16n^2)\) the terms
of degree at least two after division by \(\gamma_1|u|\) cost at
most \(4(\cosh(1/2)-1)<0.52\), using \(\Cat_k\le4^k\).
The constant term costs at most \(0.4\) when \(\gamma_1\ge40n^2\).
Rouché gives exactly one root in this disk. Conjugation and
nonnegative coefficients make it simple and negative. The
near-zero solution of \(t/(1+t)^2=u\) is \(t=u+O(u^2)\) and the
other solution is reciprocal. A disk \(|t|\le c/n^2\) maps into
the isolating disk for an absolute \(c>0\).

For \(J\ne\varnothing\) put \(r_J=\min J\). The count
\(\gamma_k(J)\) of matchings covering \(J\) lies between
\(r_J\Cat_k\binom{n-h}{2k-1}\) and \(r_J\Cat_k\binom{n-1}{2k-1}\).
For the lower bound use one endpoint at most \(r_J\) and all
other endpoints greater than \(h\). For the upper bound the
leftmost endpoint must be at most \(r_J\). For the empty mask
the count is \(\Cat_k\binom n{2k}\).
Set \(W=\sum_{J\ne\varnothing}w_Jr_J\) and
\(A(v)=\sum_{k\ge0}v^k/(k!(k+1)!)\). If \(h=o(n)\) and
\(W/n\to\lambda\in[0,\infty]\), then locally uniformly,
\begin{equation}
 \frac{Z(v/n^2)}{1+W/n}\longrightarrow
 \begin{cases}
 (A(v)+2\lambda vA'(v))/(1+\lambda), &\lambda<\infty,\\
 2vA'(v), &\lambda=\infty .
 \end{cases}\label{eq:bessel}
\end{equation}
The two binomial bounds agree at first order in each fixed
coefficient. For \(\Gamma(v/n^2)/(1+W/n)\) the coefficient
majorant in positive degree is \(\Cat_k/(2k)!+\Cat_k/(2k-1)!\).
The \(Z\) substitution changes the scaled variable by
\(O(n^{-2})\) on compacts and multiplies by \((1+v/n^2)^n\to1\).

The Bessel product \cite[\S10.21]{dlmf} gives
\(A(-x)=J_1(2\sqrt x)/\sqrt x\) and
\(A(v)=\prod_{\ell\ge1}(1+v/a_\ell)\) with
\(0<a_1<a_2<\cdots\) and \(\sum 1/a_\ell<\infty\).
For \(0<\lambda<\infty\),
\(1+2\lambda vA'/A=1+2\lambda\sum v/(v+a_\ell)\)
has positive imaginary part in the upper half-plane and positive
derivative on each real gap. Its pole limits give one simple
zero in every gap and one between \(-a_1\) and zero. The previous
zeros of \(A\) no longer vanish in \(A+2\lambda vA'\).
The series \(A'/A=\sum(v+a_\ell)^{-1}\) likewise has one
simple zero in each gap, negative imaginary part in the upper
half-plane, and no zero to the right of \(-a_1\). The last limit in
\eqref{eq:bessel} also has a simple zero at zero.
For \(\lambda=0\) use the Bessel product directly.

Rouché on disks about any fixed initial list of such limit
zeros and on a circle separating the list from all other
zeros gives precisely one finite root in each disk and none
else within the circle. Reality of coefficients makes them
real; positivity on \([0,\infty)\) makes them negative. They
have distinct moduli and the opposite extreme follows by
reciprocity. Compactness of \([0,\infty]\) removes the
subsequence restriction. Finally, for an ordinary board
with \(h\ge\epsilon n\), the first column supplies all one-rook
placements at ranks \(1,\ldots,h\), giving
\(\gamma_1\ge\sum_{i=1}^h i(n-i)\gg_\epsilon n^3\).
Any sequence of counterexamples to the ordinary-board claim
has a subsequence in this case or in the shallow case, proving
Theorem~\ref{th:extremes}.

\section*{Provenance and verification}

The results originate in MathLab notes of November 2026
developed with OpenAI models and Codex. Chengyi Fang directed
the project and selected the research scope and publication program.
Codex reconstructed and audited the proofs, wrote this manuscript
and prepared the verification material. The standard-library
program checks the path and return identities on small masks
with exact arithmetic. The general conclusions follow from
the proofs. The internal mathematical audit used AI assistance.

\end{document}